\documentclass[11pt]{article}
\usepackage[margin=1in,a4paper]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\ex}{ex}
\title{Five-cycles in graphs of maximum degree at most five}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(F(n)\) be the largest number of unoriented five-cycles in a simple
\(n\)-vertex graph of maximum degree at most five, with chords allowed.
For \(n=8q+r\ge 8\) and \(0\le r<8\), we prove that
\(F(n)=106q+a_r\), where
\((a_0,\ldots,a_7)=(0,0,16,20,38,46,72,80)\).
The sharp bound of \(53/4\) cycles per vertex is attained precisely by
disjoint unions of copies of \(\overline{K_3\sqcup C_5}\).
The proof is computer-assisted. By enumerating balls of radius two, we
show that if a vertex lies on more than 60 five-cycles, at most one
vertex of its ball has a neighbour outside the ball. At odd orders a
further count at vertices of degree below five and their neighbours
gives the required correction.
\end{abstract}


\section{Introduction}

How many five-cycles can a graph contain if each vertex has at most five
neighbours? A disjoint union of copies of \(K_6\) gives twelve cycles per
vertex. Lippner and Ortiz San Miguel~\cite[Appendix~A]{LO} observed that
one can do better with the eight-vertex graph
\[
                  H=\overline{K_3\sqcup C_5}.
\]
It is 5-regular and has 106 five-cycles. We show that this construction
has the largest possible number of five-cycles per vertex and determine
the exact maximum even when the order is not divisible by eight.

All graphs are finite, simple and undirected. Write \(c(G)\) for the number
of copies of \(C_5\) in \(G\). We count a cycle on five distinct vertices
up to rotation and reversal. Chords are allowed, and cycles with different
edge sets on the same vertices count separately. Put
\[
 F(n)=\max\{c(G): |V(G)|=n,\ \Delta(G)\le 5\}.
\]
Equivalently, \(F(n)=\ex(n,C_5,K_{1,6})\), since a vertex of degree at
least six is the centre of a copy of \(K_{1,6}\). For every nonnegative
integer \(n=8q+r\) with \(0\le r<8\), define
\begin{equation}\label{eq:B}
 B(n)=106q+a_r,\qquad
 (a_0,\ldots,a_7)=(0,0,16,20,38,46,72,80).
\end{equation}

\begin{theorem}\label{thm:main}
For every \(n\ge 8\) we have \(F(n)=B(n)\). The upper bound
\(F(n)\le B(n)\) holds for every \(n\ge 0\).
\end{theorem}

\begin{corollary}\label{cor:density}
Every graph \(G\) of maximum degree at most five satisfies
\[
                  c(G)\le \frac{53}{4}|V(G)|.
\]
Equality holds if and only if \(G\) is a disjoint union of copies of
\(H\), including the empty union.
\end{corollary}

\subsection*{Related work}

Cambie, de Joannis de Verclos and Kang~\cite[Question~24]{CJK} ask about
maximizing the number of cycles of a given length per vertex for
sufficiently large degree bounds. For five-cycles they determine
\(\ex(d+2,C_5,K_{1,d+1})\) when \(d\ge 6\)
\cite[Proposition~25]{CJK}.

Lippner and Ortiz San Miguel~\cite[Appendix~A]{LO} consider the density of
five-cycles in \(d\)-regular graphs. Their normalization counts injective
homomorphisms per vertex and thus gives \(10c(G)/|V(G)|\). They prove
optimality of the Petersen graph for \(d=3\) and of \(K_{d+1}\) for
\(d\ge 7\), leaving \(d=4,5,6\) open. They identify \(H\) as the best
example found in their search at degree five.
Corollary~\ref{cor:density} settles this case and gives uniqueness among
connected graphs even when the degrees may vary.

For triangle-free graphs of maximum degree at most five, Davey, Hurley,
de Joannis de Verclos, Kang and Volec~\cite[Theorem~1.5]{DHJKV} prove
the sharp bound \(12|V(G)|\), with equality for disjoint unions of
Clebsch graphs. Their count of induced five-cycles agrees with \(c(G)\)
in this setting, since a chord of a five-cycle creates a triangle.
The graph \(H\) contains triangles.

\subsection*{Outline of the proof}

Write \(p_G(v)\) for the number of five-cycles through \(v\). Then
\begin{equation}\label{eq:incidence}
                  5c(G)=\sum_{v\in V(G)}p_G(v).
\end{equation}
The value \(60\) of \(p_{K_6}(v)\) serves as a useful threshold.
Every five-cycle through \(v\) lies within distance two of \(v\).
We show that if \(p_G(v)>60\), the ball of radius two has so few possible
connections to its exterior that we can account for its cycles separately.
Two lower thresholds apply when \(v\) or one of its neighbours has degree
below five. These refinements matter, for instance, at order eleven,
where the bound \(12n\) would give 132 cycles and the answer is 126.

Section~\ref{sec:lower} gives the constructions. We state the local lemma
in Section~\ref{sec:local} and use it to prove both results in
Section~\ref{sec:upper}. Section~\ref{sec:search} proves the lemma by an
exhaustive search. Appendix~\ref{app:code} contains the full program.

\section{Constructions}\label{sec:lower}

As \(C_5\) is self-complementary, \(H\) is the join of an independent
set \(I\) of size three and a cycle \(Q\) of length five. A five-cycle
meets \(I\) in at most two vertices. There is one cycle avoiding \(I\).
A cycle meeting \(I\) once consists of a vertex of \(I\) and a path on
four vertices of \(Q\), giving \(3\cdot 5=15\) choices. A cycle meeting
\(I\) twice uses exactly one edge of \(Q\). Choose the pair in \(I\),
the edge of \(Q\) and a third vertex of \(Q\). This third vertex lies
between the two vertices of \(I\), and there are two ways to match
them to the ends of the edge. Hence
\[
             c(H)=1+15+\binom{3}{2}\cdot 5\cdot 3\cdot 2=106.
\]

For use at other orders, define the following graphs \(J_s\) on vertices
\(0,\ldots,s-1\). Take \(J_1=K_1\), \(J_6=K_6\) and \(J_8=H\), where
\(I=\{0,1,2\}\) and \(Q\) runs through \(3,4,5,6,7\) in this order.
Delete the edges \(01,02,34,56\) from \(K_7\) to obtain \(J_7\).
In \(J_{10}\) two vertices are adjacent when their difference modulo ten
is one of \(\pm1,\pm2,5\). For \(J_{11}\), denote vertex ten by
\(\mathrm{A}\). The entries below list the neighbours of each vertex
with larger labels, in order from \(0\) to \(\mathrm{A}\).
\[
 (\mathtt{12345},\ \mathtt{678A},\ \mathtt{3468},\ \mathtt{567},\
  \mathtt{79A},\ \mathtt{89A},\ \mathtt{9A},\ \mathtt{89},\
  \mathtt{9},\ \varnothing,\ \varnothing).
\]
Each of these graphs has maximum degree at most five.

For a labelled graph, abbreviate \(N_G(v)\) to \(N(v)\). We use the
following count both here and in the search.
\begin{equation}\label{eq:count}
 p_G(v)=
 \sum_{a\in N(v)}
 \sum_{b\in N(a)\setminus\{v\}}
 \sum_{c\in N(b)\setminus\{a,v\}}
 \bigl|\{d\in (N(c)\cap N(v))\setminus\{a,b\}:a<d\}\bigr|.
\end{equation}
The exclusions and the absence of loops ensure that \(v,a,b,c,d\)
are distinct. Exactly one direction around each cycle has \(a<d\).
Equations~\eqref{eq:incidence} and~\eqref{eq:count} give the following
counts in label order.
\[
\begin{array}{c|l|r}
 s & (p_{J_s}(v))_{v=0}^{s-1} & c(J_s)\\ \hline
 1  & 0 & 0\\
 6  & 60,60,60,60,60,60 & 72\\
 7  & 48,56,56,60,60,60,60 & 80\\
 8  & 65,65,65,67,67,67,67,67 & 106\\
 10 & 61,61,61,61,61,61,61,61,61,61 & 122\\
 11 & 57,59,59,59,60,60,59,59,59,57,42 & 126
\end{array}
\]

For \(n=8q+r\ge 8\), take one \(J_s\) for each entry \(s\) in the
middle column below, with the indicated number of additional copies of
\(H\). All unions are disjoint.
\[
\begin{array}{c|c|c|r}
 r & \text{orders of the }J_s & \text{copies of }H & \text{total cycles}\\ \hline
 0 & ()     & q   & 106q\\
 1 & (1)    & q   & 106q\\
 2 & (10)   & q-1 & 106q+16\\
 3 & (11)   & q-1 & 106q+20\\
 4 & (6,6)  & q-1 & 106q+38\\
 5 & (6,7)  & q-1 & 106q+46\\
 6 & (6)    & q   & 106q+72\\
 7 & (7)    & q   & 106q+80
\end{array}
\]
Since \(q\ge 1\), all eight constructions are feasible. Comparing the
last column with~\eqref{eq:B} gives \(F(n)\ge B(n)\) for \(n\ge 8\).

\section{Vertices on many five-cycles}\label{sec:local}

Let \(D\) be the subgraph induced by all vertices at distance at most
two from a vertex \(v\) of \(G\). Write \(U=N_G(v)\), \(d=|U|\), and
let \(X\) be the set of vertices at distance exactly two from \(v\).
Every neighbour of a vertex in \(U\) belongs to \(D\), and
\(p_D(v)=p_G(v)\). Put
\[
 m=|V(D)|,\qquad h_x=5-\deg_D(x)\quad(x\in X),\qquad
 h=\sum_{x\in X}h_x.
\]
Only vertices of \(X\) can have neighbours outside \(D\). Thus there
are at most \(h\) edges from \(D\) to its exterior, even if some vertices
in \(U\) have degree below five.

\begin{lemma}[Radius-two enumeration]\label{lem:balls}
Suppose \(\Delta(D)\le 5\). Consider the following three sets of degree
conditions and thresholds \(T\).
\[
\begin{array}{c|c|l|c}
 \text{Case}&d&\text{degrees in }D\text{ of the vertices of }U&T\\ \hline
 \mathrm{A}&5&5,5,5,5,5&61\\
 \mathrm{B}&4&5,5,5,5&45\\
 \mathrm{C}&5&4,5,5,5,5\quad\text{(degree-four vertex specified)}&58
\end{array}
\]
In each case, if \(p_D(v)\ge T\), at most one vertex \(x\in X\) has
\(h_x>0\). Table~\ref{tab:balls} gives all possible pairs \((m,h)\)
and the indicated extrema for each pair.
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Balls meeting the thresholds in Lemma~\ref{lem:balls}.
A record is one output of the search in Section~\ref{sec:search}.
Isomorphic rooted graphs may occur more than once.}
\label{tab:balls}
\smallskip
\begin{tabular}{crrr rrr}
\hline
Case & \(m\) & \(h\) & Records & \(\min p_D(v)\) & \(\max p_D(v)\) & \(\max c(D)\)\\
\hline
A & 8  & 0 & 3   & 65 & 67 & 106\\
A & 9  & 1 & 11  & 61 & 61 & 103\\
A & 10 & 0 & 28  & 61 & 68 & 122\\
A & 11 & 1 & 18  & 61 & 62 & 122\\
A & 11 & 3 & 2   & 62 & 62 & 84\\
A & 12 & 0 & 168 & 61 & 64 & 136\\
\hline
B & 7  & 0 & 1   & 48 & 48 & 80\\
B & 11 & 0 & 2   & 48 & 48 & 48\\
B & 13 & 0 & 72  & 48 & 48 & 48\\
\hline
C & 7  & 0 & 1   & 60 & 60 & 80\\
C & 9  & 0 & 19  & 58 & 60 & 103\\
C & 10 & 1 & 4   & 58 & 60 & 80\\
C & 11 & 0 & 160 & 58 & 60 & 126\\
C & 12 & 1 & 16  & 58 & 58 & 78\\
\hline
\end{tabular}
\end{table}

We prove Lemma~\ref{lem:balls} in Section~\ref{sec:search}. First we
explain why the prescribed degrees suffice. Call a vertex \emph{deficient}
if its degree in \(G\) is at most four.

\begin{lemma}\label{lem:extension}
Let \(\Delta(G)\le 5\). The conclusions and degree conditions of
Lemma~\ref{lem:balls} hold for the original ball at \(v\) in each of
the following situations, with the corresponding case letter.
\begin{enumerate}
\item[\(\mathrm{A}\)] \(p_G(v)\ge 61\).
\item[\(\mathrm{B}\)] \(p_G(v)\ge 45\) and \(v\) is deficient.
\item[\(\mathrm{C}\)] \(p_G(v)\ge 58\) and \(v\) has a deficient neighbour,
which we specify.
\end{enumerate}
\end{lemma}

\begin{proof}
Add leaves at \(v\) until its degree is the required \(d\). Next add
leaves at each of its \(d\) neighbours to obtain the prescribed degrees.
In case C the specified vertex is an original neighbour of \(v\).
The hypotheses ensure that all degree increments are nonnegative.
These additions preserve the maximum degree bound and create no cycles.

Apply Lemma~\ref{lem:balls} to the resulting ball. In every row of
Table~\ref{tab:balls}, \(h\le 3\), so every vertex of the second layer
has degree at least two in the ball. A leaf added at a neighbour of
\(v\) would be a second-layer vertex of degree one in the ball. Moreover, any leaf added at
\(v\) in the first step would require four such leaves in the second
step. Hence neither step added any vertices.
\end{proof}

\section{The upper bound and equality}\label{sec:upper}

\begin{lemma}\label{lem:super}
For all nonnegative integers \(s,t\),
\[
                         B(s+t)\ge B(s)+B(t).
\]
\end{lemma}

\begin{proof}
The difference \(53n-4B(n)\) depends only on \(n\bmod 8\). Its values,
indexed cyclically modulo eight, are
\begin{equation}\label{eq:delta}
 (\delta_0,\ldots,\delta_7)=(0,53,42,79,60,81,30,51).
\end{equation}
We need \(\delta_{i+j}\le\delta_i+\delta_j\). This is immediate if
either index is zero. If both indices avoid \(0\) and \(6\), the
right-hand side is at least \(84\), whereas the left-hand side is at
most \(81\). For the remaining pairs, the differences
\(\delta_{6+j}-\delta_j\), in order of increasing \(j\), are
\[
                  30,\ -2,\ -42,\ -26,\ -18,\ -2,\ 30,\ 30.
\]
Each is at most \(\delta_6=30\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to prove the upper bound. Suppose \(G\) is a counterexample
of minimum order \(n\). On any fixed set of five vertices there are at
most \(5!/10=12\) five-cycles. Thus \(c(G)\le 12\binom{n}{5}\le B(n)\)
for \(n\le 5\), and we may assume \(n\ge 6\).

By minimality and Lemma~\ref{lem:super}, \(G\) is connected. Indeed,
the bounds for two nonempty unions of components would add to at most
\(B(n)\). Also \(G\) has no bridge, since deleting a bridge preserves
every cycle and gives the same contradiction.

We claim that the following bounds hold in \(G\).
\begin{align}
 p_G(v)&\le 60 &&\text{for every vertex }v,\label{eq:all}\\
 p_G(v)&\le 44 &&\text{if }v\text{ is deficient},\label{eq:def}\\
 p_G(v)&\le 57 &&\text{if }v\text{ has a deficient neighbour}.\label{eq:nbr}
\end{align}
Otherwise Lemma~\ref{lem:extension} places the ball \(D\) at a violating
vertex in case A, B or C, respectively.

If \(h\le 1\), there is at most one edge between \(D\) and its exterior.
Connectedness and the absence of bridges imply \(G=D\). In each such
row of Table~\ref{tab:balls} we have \(c(D)\le B(m)\), as is seen from
\[
\begin{array}{c|rrrrrrr}
m&7&8&9&10&11&12&13\\ \hline
B(m)&80&106&106&122&126&144&152
\end{array}
\]
This contradicts the choice of \(G\).

The only remaining row is case A with \(m=11\) and \(h=3\). All edges
leaving \(D\) are incident with one vertex \(z\in X\).
Let \(G'=G-(V(D)\setminus\{z\})\), so that \(D\) and \(G'\) share just
\(z\). Every cycle is contained in one of these two graphs. Indeed,
deleting \(z\) from a cycle through it leaves a connected path, and
there is no edge from \(D-z\) to \(G'-z\). Since \(|V(G')|=n-10\),
Table~\ref{tab:balls}, minimality and Lemma~\ref{lem:super} give
\[
 c(G)=c(D)+c(G')\le 84+B(n-10)
      \le B(10)+B(n-10)\le B(n).
\]
This proves~\eqref{eq:all}--\eqref{eq:nbr}.

By~\eqref{eq:incidence} and~\eqref{eq:all}, \(c(G)\le 12n\). Suppose
now that \(n\) is odd. The degree sum is even, so some vertex is
deficient. We show that
\begin{equation}\label{eq:loss}
                \sum_{v\in V(G)}(60-p_G(v))\ge 28.
\end{equation}
Every summand is nonnegative. If two or more vertices are deficient,
they contribute at least \(2\cdot 16=32\) by~\eqref{eq:def}. If there
is a unique deficient vertex \(z\), its degree is even, since all other
\(n-1\) vertices have degree five. When \(\deg_G(z)=4\), the vertex
\(z\) and its four neighbours contribute at least \(16+4\cdot 3=28\)
by~\eqref{eq:def} and~\eqref{eq:nbr}. When \(\deg_G(z)\le 2\), there
is at most one pair of neighbours of \(z\) on a cycle through \(z\).
Fix an order on this pair. The two internal vertices of a path of
length three between them avoiding \(z\) have at most four choices each,
one from the neighbourhood of each endpoint. Hence \(p_G(z)\le 16\),
which gives a loss of at least \(44\) and proves~\eqref{eq:loss}.

For odd \(n\) it follows that \(5c(G)\le 60n-28\), so integrality gives
\(c(G)\le 12n-6\). Thus \(c(G)\le L(n)\) for
\(L(n)=12n-6(n\bmod 2)\). The comparison for eight successive orders is given by the following table.
\[
\begin{array}{c|rrrrrrrr}
 n&6&7&8&9&10&11&12&13\\ \hline
 B(n)&72&80&106&106&122&126&144&152\\
 L(n)&72&78&96&102&120&126&144&150
\end{array}
\]
Since \(B(n+8)-L(n+8)=B(n)-L(n)+10\), we have \(L(n)\le B(n)\) for
all \(n\ge 6\). This final contradiction proves the upper bound.
Section~\ref{sec:lower} supplies equality for every \(n\ge 8\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:density}]
Theorem~\ref{thm:main} and~\eqref{eq:delta} give \(4c(G)\le 53|V(G)|\),
with strict inequality unless the order is divisible by eight. If
equality holds, each component must attain equality. Let \(C\) be any
such component. By~\eqref{eq:incidence} the mean of \(p_C(v)\) is
\(265/4\), so \(p_C(v)\ge 67\) for some \(v\).

By case A of Lemma~\ref{lem:extension}, the only possible orders of
the ball at \(v\) are eight and ten. In both rows \(h=0\), so the ball
is the whole component and is 5-regular. Divisibility by eight forces
\(|V(C)|=8\). Its complement is 2-regular and hence is \(C_8\),
\(C_4\sqcup C_4\) or \(K_3\sqcup C_5\). In the first two cases
\eqref{eq:count} gives respectively 65 and 60 five-cycles through each
vertex of \(C\), for totals of 104 and 96. Only \(C\cong H\) remains.
Conversely, \(c(H)=106\), and the counts add over components.
\end{proof}

\section{Proof of the radius-two enumeration}\label{sec:search}

We prove Lemma~\ref{lem:balls}. Our first task is to bound the number
of cycles through the root before we have chosen any edges inside the
second layer. For this purpose we express twice the cycle count as a
sum of contributions from individual vertices of \(X\) and a constant
depending on \(D[U]\), less two nonnegative correction terms.

\subsection{Encoding a ball}

Label \(U=\{0,\ldots,d-1\}\), put \(L=D[U]\) and \(Y=D[X]\), and write
\(A_i=N_L(i)\) and \(b_i=|A_i|\). Put \(e_i=1\) at the specified
vertex in case C and \(e_i=0\) elsewhere, including everywhere in
cases A and B. For each \(x\in X\) let
\[
                       S_x=N_D(x)\cap U,\qquad t_x=|S_x|.
\]
These nonempty sets may repeat. Counting the neighbours of \(i\) other
than \(v\) gives
\begin{equation}\label{eq:demand}
          |\{x\in X:i\in S_x\}|=4-b_i-e_i\qquad(i\in U).
\end{equation}
We also have \(\deg_Y(x)\le 5-t_x\). Conversely, given \(L\), such a
multiset of subsets of \(U\) and such a graph \(Y\) on their occurrences,
join \(v\) to \(U\) and each \(x\) to \(S_x\). The resulting graph has
precisely the prescribed degrees at \(v\) and \(U\), and every vertex
of \(X\) is at distance two. This constructs all balls under
consideration before testing the threshold. In particular,
\(|X|\le\sum_x t_x\le 4d\).

\subsection{Counting by the opposite edge}

A cycle \(v,a,b,c,d',v\) has a unique edge \(bc\) opposite \(v\) in
the cyclic order. Fix an ordering of the ends of each possible opposite
edge. To complete that edge to a cycle we choose distinct neighbours
of its two ends in \(U\), avoiding the ends themselves. The fixed
ordering counts each cycle once, even in the presence of chords.

For an edge \(ij\in E(L)\) the two choices come from
\(A_i\setminus\{j\}\) and \(A_j\setminus\{i\}\). For an edge \(ix\)
between the layers they come from \(A_i\) and \(S_x\setminus\{i\}\).
For \(xy\in E(Y)\) the sets of choices are \(S_x\) and \(S_y\).
Subtracting pairs of equal vertices in each case gives the quantities
\begin{align*}
 P_0&=\sum_{ij\in E(L)}
       \bigl((b_i-1)(b_j-1)-|A_i\cap A_j|\bigr),\\
 f(S)&=\sum_{i\in S}\bigl((|S|-1)b_i-|A_i\cap S|\bigr),\\
 w(S,R)&=|S||R|-|S\cap R|.
\end{align*}
Thus
\begin{equation}\label{eq:opposite}
 p_D(v)=P_0+\sum_{x\in X} f(S_x)+\sum_{xy\in E(Y)}w(S_x,S_y).
\end{equation}

The contribution of an edge \(xy\) can be divided between its ends by
writing
\[
 2w(S_x,S_y)=t_x^2+t_y^2-\ell_{xy},\qquad
 \ell_{xy}=(t_x-t_y)^2+2|S_x\cap S_y|.
\]
Set
\[
 W(S)=2f(S)+(5-|S|)|S|^2,\qquad
 K=2(P_0-T)+\sum_{x\in X}W(S_x).
\]
Since \(\deg_Y(x)=5-t_x-h_x\), summing over the edges of \(Y\)
in~\eqref{eq:opposite} yields the identity
\begin{equation}\label{eq:balance}
 2\bigl(p_D(v)-T\bigr)
     =K-\sum_{x\in X}h_x t_x^2-\sum_{xy\in E(Y)}\ell_{xy}.
\end{equation}
The value of \(K\) is known once the multiset is chosen. Both sums
subtracted from it are nonnegative. We can therefore discard a multiset
if \(K<0\), and for the others we need only generate graphs \(Y\) for
which the combined cost of the two sums is at most \(K\).

\subsection{Enumerating the multisets}

Enumerate labelled graphs on \(U\) in increasing order of the binary
mask of their edges, with pairs in lexicographic order. Whenever a new
graph appears, keep it and mark all its images under permutations of
\(U\) as seen. This gives one representative of each isomorphism class
of \(L\). In case C try every choice of specified vertex in each
representative, so the permutation used to select \(L\) loses no
possibility for the mark. Discard a choice if any right-hand side
of~\eqref{eq:demand} is negative.

List the nonempty sets \(S\subseteq U\) that avoid indices of zero
demand in~\eqref{eq:demand}. Order them by decreasing size, breaking
ties by increasing \(\sum_{i\in S}2^i\). Starting with the demands
in~\eqref{eq:demand}, append sets in nondecreasing order of list index.
Each time a set is appended, decrease the remaining demands of its
elements by one, allowing no demand to become negative. Reusing the
last index allows repetitions. Each feasible multiset has exactly one
such sorted sequence.

To bound the weight of all possible continuations, let \(r_i\) be the
remaining demands. If the next list index is at least \(j\), put
\[
 M_{ji}=\max\left(\{0\}\cup
 \left\{\frac{60W(S)}{|S|}:
       i\in S,\ S\text{ has list index at least }j\right\}\right).
\]
These are integers because \(1\le |S|\le 5\). Split the weight of each
future set equally among its elements. Every occurrence of \(i\) then
accounts for at most \(M_{ji}/60\), so the total additional weight is at
most \(\sum_i r_i M_{ji}/60\). If adding this bound to \(2(P_0-T)\)
and the weights already chosen gives a negative number, no continuation
can reach \(K\ge 0\). The same holds for all larger starting indices,
since \(M_{ji}\) is nonincreasing in \(j\). At zero remaining demand
retain the multiset precisely when \(K\ge 0\).

\subsection{Enumerating the second-layer edges}

Give the occurrences of sets separate indices \(0,\ldots,|X|-1\), even
for equal sets. Initially each \(x\) has capacity \(u_x=5-t_x\), and the
remaining balance is \(K\). Process the vertices in index order. At
vertex \(x\), all edges to earlier vertices have been decided. Choose
a set \(J\) of later neighbours with positive capacity, where
\(k=|J|\le u_x\). This fixes \(h_x=u_x-k\), so subtract
\[
                    (u_x-k)t_x^2+\sum_{y\in J}\ell_{xy}
\]
from the balance. Decrease \(u_x\) by \(k\) and each \(u_y\) for
\(y\in J\) by one. Discard a choice if the balance becomes negative.
In particular, one may omit a candidate \(y\) from the outset if
\(\ell_{xy}\) alone exceeds the current balance.

Each simple graph \(Y\) within the degree bounds specifies exactly one
sequence of choices of later neighbours. If \(p_D(v)\ge T\), its final
balance is nonnegative by~\eqref{eq:balance}, so all intermediate
balances are nonnegative as well. Conversely, each completed sequence
has final balance \(2(p_D(v)-T)\ge 0\). This proves that the two stages
together cover exactly the required balls up to the allowed labellings.

\subsection{Results of the computation}

For each completed sequence the program reconstructs \(D\) and computes
all \(p_D(w)\) by~\eqref{eq:count}. It checks the final balance against
the count at \(v\), verifies the individual values \(h_x\) from the
degrees and tests that at most one is positive. It obtains \(c(D)\)
from~\eqref{eq:incidence}. The intermediate counts are as follows,
with multisets summed over representatives and choices of the mark.
\[
\begin{array}{c|r|r|r}
 \text{Case}&\text{representatives of }L&\text{retained multisets}&
 \text{completed records}\\ \hline
 \mathrm{A}&34&14590&230\\
 \mathrm{B}&11&2040&75\\
 \mathrm{C}&34&26385&200
\end{array}
\]
Grouping the 505 records by case, \(m\) and \(h\) gives
Table~\ref{tab:balls}. This completes the proof of
Lemma~\ref{lem:balls}.\hfill\(\square\)

\clearpage
\appendix
\section{Reproducing the enumeration}\label{app:code}

Run this standard-library Python~3 program with assertions enabled.
It prints the intermediate counts for each case followed by its rows
of Table~\ref{tab:balls}. The root is \texttt{d} and the second layer
starts at \texttt{d+1}. In \texttt{fill}, \texttt{K} is \(2(P_0-T)\)
plus the weights chosen so far. In \texttt{extend}, \texttt{R} is the
remaining balance in~\eqref{eq:balance}.

\begingroup
\fontsize{9}{9.8}\selectfont
\begin{verbatim}
from itertools import combinations, permutations
from collections import defaultdict

def graphs(d):
    pairs = list(combinations(range(d), 2))
    seen = set()
    for m in range(2**len(pairs)):
        E = [(i,j) for k,(i,j) in enumerate(pairs) if m >> k & 1]
        if frozenset(E) in seen:
            continue
        for p in permutations(range(d)):
            seen.add(frozenset(tuple(sorted((p[i],p[j]))) for i,j in E))
        yield E

def adj(n, E):
    g = [set() for _ in range(n)]
    for i,j in E:
        g[i].add(j)
        g[j].add(i)
    return g

def count(g, v):
    return sum(1 for a in g[v] for b in g[a]-{v}
               for c in g[b]-{a,v} for d in (g[c] & g[v])-{a,b} if a < d)

def choices(d, E, mark, T):
    U = range(d)
    A = adj(d, E)
    b = list(map(len,A))
    r = [4-b[i]-(i == mark) for i in U]
    if min(r) < 0:
        return
    P = sum((b[i]-1)*(b[j]-1)-len(A[i] & A[j]) for i,j in E)
    sets = [{i for i in U if m >> i & 1} for m in range(1,2**d)]
    sets = [s for s in sets if all(r[i] for i in s)]
    sets.sort(key=lambda s: -len(s))
    W = [2*sum((len(s)-1)*b[i]-len(A[i] & s) for i in s)
         + (5-len(s))*len(s)**2 for s in sets]
    N = len(sets)
    M = [[0]*d for _ in range(N+1)]
    for j in reversed(range(N)):
        M[j] = M[j+1].copy()
        for i in sets[j]:
            M[j][i] = max(M[j][i], 60*W[j]//len(sets[j]))

    def fill(k, r, X, K):
        if not any(r):
            if K >= 0:
                yield X,K
            return
        for j in range(k,N):
            if 60*K + sum(r[i]*M[j][i] for i in U) < 0:
                break
            s = sets[j]
            if all(r[i] for i in s):
                yield from fill(j, [r[i]-(i in s) for i in U], X+[s], K+W[j])

    yield from fill(0, r, [], 2*(P-T))
\end{verbatim}
\newpage
\begin{verbatim}
def completions(X, K):
    n = len(X)
    t = list(map(len,X))
    cost = [[(t[i]-t[j])**2 + 2*len(X[i] & X[j])
             for j in range(n)] for i in range(n)]

    def extend(i, u, Y, R):
        if i == n:
            yield u,Y,R
            return
        pool = [j for j in range(i+1,n) if u[j] and cost[i][j] <= R]
        for k in range(min(len(pool),u[i])+1):
            left = R - (u[i]-k)*t[i]**2
            if left < 0:
                continue
            for J in combinations(pool,k):
                rest = left - sum(cost[i][j] for j in J)
                if rest >= 0:
                    a = u.copy()
                    a[i] -= k
                    for j in J:
                        a[j] -= 1
                    yield from extend(i+1, a, Y+[(i,j) for j in J], rest)

    yield from extend(0, [5-z for z in t], [], K)

for name,d,T in [('A',5,61), ('B',4,45), ('C',5,58)]:
    reps = list(graphs(d))
    data = defaultdict(list)
    multisets = 0
    for E in reps:
        for mark in (range(d) if name == 'C' else [-1]):
            for X,K in choices(d,E,mark,T):
                multisets += 1
                a = d+1
                m = a+len(X)
                F = E + [(i,d) for i in range(d)]
                F += [(i,a+j) for j,s in enumerate(X) for i in s]
                for h,Y,R in completions(X,K):
                    g = adj(m, F+[(a+i,a+j) for i,j in Y])
                    assert [5-len(g[i]) for i in range(a,m)] == h
                    assert sum(z > 0 for z in h) <= 1
                    p = [count(g,v) for v in range(m)]
                    assert 2*(p[d]-T) == R and sum(p)%5 == 0
                    data[m,sum(h)].append((p[d],sum(p)//5))
    print(name,len(reps),multisets,sum(map(len,data.values())))
    for (m,h),records in sorted(data.items()):
        ps,cs = zip(*records)
        print(name,m,h,len(records),min(ps),max(ps),max(cs))
\end{verbatim}
\endgroup

\bibliographystyle{plain}
\bibliography{refs}

\end{document}